\documentclass[11pt,letterpaper]{article}
\usepackage[margin=0.93in,top=0.86in,bottom=0.86in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,fancyhdr,xcolor}
\usepackage[colorlinks=true,linkcolor=teal!48!black,urlcolor=teal!48!black,citecolor=teal!48!black]{hyperref}
\hypersetup{pdftitle={A sharp lower bound for directed four-cycles at every triangle density},pdfsubject={Tournament limits and the Linial--Morgenstern problem}}
\ifdefined\pdfmapfile\pdfmapfile{+cm.map}\pdfmapfile{+symbols.map}\fi
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\begin{document}\thispagestyle{plain}
{\color{teal!48!black}\small\sffamily Proofs \& People\enspace /\enspace Research draft for independent review\par}
\vspace{7pt}
{\raggedright\fontsize{24.88}{28}\selectfont\bfseries A sharp lower bound for directed\\four-cycles at every triangle density\par}
\vspace{7pt}

\par\medskip{\small\noindent\textbf{Offered by Jonathan A. Noel, University of Victoria.} I am giving this draft away under \href{https://creativecommons.org/publicdomain/zero/1.0/}{\underline{CC0}}. If you check, develop and write up the proof, you are welcome to publish the resulting paper under your own names. A personal acknowledgement to me is optional. Please visit \href{https://proofsandpeople.org/\#P000029}{\underline{Proofs and People project P000029}} to join the team or volunteer to coordinate it.\par}\medskip
\textbf{Abstract.}
How few directed four-cycles can a tournament contain if its directed triangle density is known? We prove the sharp power inequality $t(C_4)\ge\sqrt 2\,t(C_3)^{3/2}$ for every tournament limit and identify all positive-density equality cases. The proof combines a simple scaling property of ordered copies with an exact seven-vertex flag certificate. The certificate treats a real interval of supporting slopes. Scaling then gives every tangent to the power curve. This settles the Linial--Morgenstern conjecture at every balanced point and gives strict inequality above the power curve at each intervening positive density.

\section{The bound and its normalization}\label{sec:statement}
Write $C_j$ for the directed cycle of length $j$. A tournament kernel on a probability space is a measurable function $W$ with $0\le W\le1$ and $W(x,y)+W(y,x)=1$ almost everywhere. Take independent samples $x_1,\ldots,x_j$. Conditional on the samples, orient each pair independently, with arc probability $W(x_i,x_k)$. Thus
\[
 t(C_j,W)=\int \prod_{i=1}^j W(x_i,x_{i+1})\,d\mu^j,\qquad x_{j+1}=x_1.
\]
Set $s=t(C_3,W)$, $r=t(C_4,W)$. A quasirandom part has kernel $1/2$. In an ordered sum all arcs between different parts point from the earlier part to the later one.
\begin{theorem}\label{th:main}
Every tournament limit satisfies
\[
                         r\ \ge\ \sqrt 2\,s^{3/2}.
\]
For $s>0$, equality holds precisely for ordered sums of $k$ equal quasirandom parts, up to equivalence of tournament limits. In particular, for every positive integer $k$,
\[
          \min\{r:s=1/(8k^2)\}=1/(16k^3).
\]
At every other fixed $s\in(0,1/8]$ the minimum is strictly larger than $\sqrt2\,s^{3/2}$.
\end{theorem}
For a random three-set let $c_3$ be the probability it is cyclic. For a random four-set let $c_4$ be the probability it contains a directed four-cycle. Then $c_3=2s$ and $c_4=6r$: there are two cyclic orders on three labelled vertices and six on four, and a tournament on four vertices contains at most one directed Hamilton cycle. In this convention the bound is $c_4\ge3c_3^{3/2}$. The admissible range is $0\le s\le1/8$; the degree calculation in Section~\ref{sec:equality} gives the upper endpoint.

\paragraph{Proof in brief.}
If the inequality failed, taking equal ordered copies would move the failure arbitrarily close to zero triangle density. At a minimizer of a corresponding linear objective, the first variations supply local inequalities. An exact seven-vertex identity makes their simultaneous satisfaction impossible at a negative minimum. Strict positivity in the same identity forces two equations on every typical arc at equality.

\clearpage
\section{The fixed-density problem and its history}\label{sec:history}
Two cyclic triangles sharing an edge span a directed four-cycle. Linial and Morgenstern exploited this observation by counting triangles through a random edge. Nonnegativity of their variance gives $r\ge 4s^2$. Keeping more information at the same edge, they obtained
\[
                         r\ge\frac{12s^2}{1+16s}.
\]
This bound is sharp at $s=1/32$ and $s=1/8$. They also computed numerical bounds using four-vertex flags rooted at an edge and host tournaments on six vertices~\cite[Proposition~2.4, Lemma~2.5 and Appendix~A]{LM}.

Their 2014 conjecture proposes an ordered sum of quasirandom parts~\cite{ChG} at each fixed triangle density. Within this family they proved that a minimizing choice of masses has all but at most one positive part equal, with the exceptional part smaller. They observed the parallel with the undirected clique-density problem, in which an extremal multipartite graph has the same pattern of part sizes~\cite[Conjecture~2.2, Remark~2.3 and Lemma~2.7]{LM}.

Chan, Grzesik, Kr\'al' and Noel proved the full conjectured minimum for $1/72\le s\le1/8$ by expressing cycle densities as traces of powers of a tournament matrix. Their spectral constraints identify the minimum in the two- and three-part regimes. In the four-part regime the same relaxation admits values below the conjectured minimum~\cite[Corollary~12 and Section~5]{CGKN}. Ma and Tang subsequently treated other cycle lengths near maximum triangle density and proved the part-size optimization for all real moment orders $q>p>1$~\cite[Theorems~1.3 and~1.4]{MT}.

\begin{figure}[htbp]\centering
\includegraphics[width=.89\linewidth]{figures/historical_bounds.pdf}
\caption{The earlier $4/3$ benchmark and two Linial--Morgenstern bounds compared with the power inequality and the proposed minimum. The lower axis is $d=\sqrt{8s}$ and the upper axis labels selected balanced part counts $k=1/d$. At $d=0$ the ratios are interpreted as one-sided limits.}\label{fig:history}
\end{figure}

\clearpage
\section{Why the constant is \texorpdfstring{$\sqrt2$}{the square root of two}}\label{sec:constant}
Consider an ordered sum of fair parts of masses $w_1,w_2,\ldots$ with total mass one. A cycle must stay in a single part. Conditioning on the part therefore gives
\[
                    8s=\sum_i w_i^3,\qquad 16r=\sum_i w_i^4.
\]
There is a convenient way to read these two moments. Choose a random vertex and let $X$ be the mass of its part. The part of size $w_i$ is chosen with probability $w_i$, so $8s=\E X^2$ and $16r=\E X^3$. Jensen's inequality for $z\mapsto z^{3/2}$ gives $16r\ge(8s)^{3/2}$, with equality exactly when $X$ is constant. This explains both the coefficient and the balanced examples. Theorem~\ref{th:main} extends the inequality to kernels with completely arbitrary internal and external orientations.

Write $g(s)$ for the four-cycle density in the Linial--Morgenstern construction at triangle density $s$. For $k$ equal large parts and one smaller part, write their masses as $1/(k+x)$ and $x/(k+x)$, respectively, with $0\le x\le1$. This parametrizes the interval between the $k$- and $(k+1)$-part balanced values. It also distinguishes two questions: the power bound asks for a universal coefficient, whereas the fixed-density conjecture asks for the full function $g(s)$. At every nonbalanced positive density $g(s)>\sqrt2\,s^{3/2}$. Figure~\ref{fig:gap} displays that difference on a scale on which it is visible.

\begin{figure}[htbp]\centering
\includegraphics[width=.96\linewidth]{figures/cycle_density_gap.pdf}
\caption{The horizontal coordinate $u=(8s)^{-1/2}$ equals the number of parts at a balanced example. The vertical coordinate is the four-cycle density divided by the power bound. Every circle lies at height one. At a noninteger $u$, the upper curve is achieved by the displayed family of ordered constructions. Its extremality is known for $u\le3$~\cite{CGKN} and conjectured in general~\cite{LM}.}\label{fig:gap}
\end{figure}

\clearpage
\section{An arbitrary density reduces to a small slope}\label{sec:dilation}
For a real parameter $p>0$ put
\[
                 H_p(W)=r-\frac{3p}{4}s+\frac{p^3}{32}.
\]
The line $r=3ps/4-p^3/32$ is tangent to $r=\sqrt2\,s^{3/2}$ at $s=p^2/8$. Equivalently, direct maximization gives
\begin{equation}\label{eq:sup}
       \sup_{p>0}\left(\frac{3p}{4}s-\frac{p^3}{32}\right)=\sqrt2\,s^{3/2}.
\end{equation}
For $s>0$ the maximizing parameter is $p=\sqrt{8s}$. For $s=0$ the conclusion follows from $r\ge0$. The parameter $p$ need not be the reciprocal of an integer.

Given \emph{any} kernel $W$, form $W^{(m)}$ from $m$ equal ordered copies of it, using the ordered-sum operation of tournament limit theory~\cite{Thorn}. A closed directed walk cannot leave one copy and then return. Its $j$ vertices fall in one common copy with probability $m^{1-j}$. Thus $s(W^{(m)})=s/m^2$ and $r(W^{(m)})=r/m^3$, giving the identity
\begin{equation}\label{eq:dilation}
                      H_{p/m}(W^{(m)})=m^{-3}H_p(W).
\end{equation}
A counterexample to any tangent would consequently give counterexamples with arbitrarily small slopes. It suffices to prove $H_q\ge0$ for every kernel and every real $q$ in one interval $(0,\delta)$. For example, at $s=1/100$, the required tangent has parameter $\sqrt2/5$. Equation~\eqref{eq:dilation} takes it to $\sqrt2/(5m)$, which enters that interval. It follows that $r\ge\sqrt2/1000$ there; the equality argument in Section~\ref{sec:equality} makes the inequality strict. This is a density strictly between the three- and four-part points.
\begin{figure}[htbp]\centering
\includegraphics[width=.94\linewidth]{figures/ordered_kernels.pdf}
\caption{A kernel matrix records the probability of the arc from its row vertex to its column vertex. Fair diagonal blocks give the balanced extremizers. Repeating an arbitrary kernel on the diagonal gives the scaling identity~\eqref{eq:dilation}. Orientations between copies force the successive copy indices of a directed path to be nondecreasing.}\label{fig:blocks}
\end{figure}

\clearpage
\section{What a minimizer must satisfy}\label{sec:variations}
Fix $p>0$. Write $a=3p/4$, $b=p^3/32$ and $H=r-as+b$. We may represent a tournament limit on $[0,1]$ with Lebesgue measure. The space of limits modulo kernel equivalence is compact, and the cycle densities are continuous~\cite{Thorn,CGKN,Raz}. If a counterexample to $H\ge0$ exists, a global minimizer has $H<0$. At a minimum, redistributing the vertex mass, reversing a small fraction of selected edges, or adding a small class of new vertices cannot decrease the objective. Each of these operations gives local information. The next lemma also applies when a global minimum equals zero. Write $W^j$ for the integral kernel of the $j$-step walk operator, and write $s_x,r_x$ for the cycle densities conditional on the first vertex being $x$.
\begin{lemma}\label{lem:var}
At a global minimizer with $H\le0$, put $B_x=r_x-3as_x/4$, $w_x(z)=W(x,z)$, $d_x=\int w_x$, and $U(x,y)=2W(x,y)-1$. The vertex assertions hold for almost every $x$, and the pair assertions for almost every $(x,y)$.
\begin{align}
 B_x&=r-3as/4,\label{eq:root}\\
 W(x,y)\big[W^3(x,y)-W^3(y,x)-\tfrac{3a}{4}(W^2(x,y)-W^2(y,x))\big]&\ge0,\label{eq:edge}\\
 -B_x+as/4-b&\ge0,\label{eq:rootpos}\\
 (1-3a/2)(d_x-d_y)^2-\|U(w_x-w_y)\|_2^2&\ge0.\label{eq:clone}
\end{align}
\end{lemma}
\begin{proof}
Reweight the vertex measure by $(1+\varepsilon f)\,d\mu$ for any bounded, mean-zero $f$. The derivative of $H$ is $\int f(x)(4r_x-3as_x)\,d\mu(x)$ by cyclic symmetry. Both signs of $\varepsilon$ are admissible, so this derivative vanishes. This proves \eqref{eq:root}. The left side of \eqref{eq:rootpos} consequently equals $-H$.

For any measurable $0\le h\le1$, replace $W(x,y)$ by
\[
 W(x,y)+\varepsilon[W(y,x)h(y,x)-W(x,y)h(x,y)] .
\]
This is a tournament kernel for $0\le\varepsilon\le1$. Differentiating the directed cycle densities by choosing the changed edge shows that the right derivative of $H$ is four times the integral of the left side of \eqref{eq:edge} against $h$. It is nonnegative for every $h$, proving \eqref{eq:edge}.

For the third perturbation, insert a new class of infinitesimal mass whose outgoing profile to the old vertices is $q(z)\in[0,1]$. This means scaling the old mass to $1-\varepsilon$ and giving the new class mass $\varepsilon$ with outgoing probabilities $q(z)$ and any internal tournament kernel. At order $\varepsilon$ at most one vertex of a cycle is in the new class. Therefore
\[
 L(q)=4\langle q,W^2(1-q)\rangle-3a\langle q,W(1-q)\rangle\ge4r-3as.
\]
For $q=w_x$ this is equality by \eqref{eq:root}. Evaluate $L$ at $(w_x+w_y)/2$ and subtract the average of its values at $w_x,w_y$. Four times the difference is $\langle h,(4W^2-3aW)h\rangle$ for $h=w_x-w_y$. Writing $W=(J+U)/2$ with $J$ the constant-one kernel, we have $J^2=J$, $U^*=-U$, and $JU+UJ$ skew-adjoint. Thus the quadratic form equals $(1-3a/2)(\int h)^2-\|Uh\|_2^2$, proving \eqref{eq:clone}.
\end{proof}

Equation~\eqref{eq:root} says that the cost of adding a little more mass to an existing vertex is the same almost everywhere. Equation~\eqref{eq:clone} compares two available outgoing profiles with their average. The latter is itself admissible. This simple observation produces a squared norm involving the difference of the two rows. All four relations will be used at the same hypothetical minimizer.

\clearpage
\section{A seven-vertex identity with a real parameter}\label{sec:certificate}
We use the positive semidefinite flag inequalities of Razborov~\cite{Raz}; his differential calculus also provides the general context for variational arguments at a minimizer. Linial and Morgenstern~\cite[Appendix A]{LM} used flag computations to investigate this particular extremal curve. Here the certificate is a family of exact identities with a real parameter $t=\sqrt p$. A useful point to keep in mind is that the identity to be verified has right-hand side zero. At a negative minimum one term in its expectation would be strictly positive and all the others would be nonnegative or zero. This will rule out the minimum.

Sample seven independent vertices of $W$ and orient each pair independently given its endpoints. Let $T$ be the resulting unlabelled tournament. For a labelled pattern, its coefficient on $T$ is the number of the $7!$ orders of the vertices of $T$ realizing the pattern. Dividing by $7!$ and averaging over $T$ recovers its density. There are 456 possible host types. We represent the terms below by their columns of host coefficients.

\textbf{Gram terms.} Fix an ordered root type $\tau$ on $h\in\{1,2,3,4,5\}$ vertices and use flags with $m=\lfloor(7-h)/2\rfloor$ additional vertices. These are induced extensions, up to permutations fixing the roots. Let $M_T^\tau(i,j)$ count orders with root $\tau$ and with extensions $i,j$ on the next two disjoint $m$-sets. The expectation of $M_T^\tau$ is $7!$ times the expectation of the outer product of the conditional extension probabilities, multiplied by the indicator for the root type. More explicitly, if $v$ is the conditional vector of extension probabilities at the sampled roots and $I_\tau$ indicates their orientation, then
\[
                \E M_T^\tau=7!\,\E[I_\tau vv^{\mathsf T}].
\]
For any vector $u$, the associated quadratic form is $7!\,\E[I_\tau(u^{\mathsf T}v)^2]\ge0$. Disjoint free sets give the product of conditional probabilities. This is the flag-product positivity used below.

For each of the 20 root types the data specify an integer polynomial matrix $B_\tau(t)$. With $Q_\tau$ a symmetric matrix of variables, the host expression is
\[
 \big\langle Q_\tau,\ B_\tau(t)^{\mathsf T}M_T^\tau B_\tau(t)\big\rangle .
\]
The matrix inner product is $\langle A,B\rangle=\operatorname{tr}(A^{\mathsf T}B)$. Each entry on or above the diagonal of $Q_\tau$ gives a column. Nonnegativity in expectation follows whenever $Q_\tau\succeq0$.

\textbf{Scalar terms.} The following columns come from Lemma~\ref{lem:var}. Each inequality is averaged with the indicator of its indicated flag. A rooted flag fixes its free vertices only up to permutations. In the last family both signs of the multiplier are allowed.
\begin{center}\small
\begin{tabular}{@{}p{.79\linewidth}r@{}}\toprule
Host expression & Columns\\\midrule
Edge variation \eqref{eq:edge} on a five-vertex flag containing $x\to y$ and a return path from $y$ to $x$ &61\\
Root variation \eqref{eq:rootpos} on each four-vertex flag rooted at $x$ &12\\
Row comparison \eqref{eq:clone} on a four-vertex flag containing $x\to y$ and a return path &8\\
Vertex stationarity from \eqref{eq:root}, using $B_x-\E B_x$ on a three-vertex flag or $B_x-B_y$ on a four-vertex flag &16\\\bottomrule
\end{tabular}
\end{center}
For the edge test, the root arc in the flag already supplies $W(x,y)$. All auxiliary integration vertices in each product are distinct and independent conditional on its roots. For example, the squared norm in \eqref{eq:clone} uses two independent integrations for the two occurrences of $w_x-w_y$. The code multiplies the scalar columns by positive constants and powers of $t$, which preserves their signs for $t>0$.

\subsection{Continuing a strict solution away from zero}
In a sharp identity every square with positive weight must vanish at equality. The flag distributions of the ordered equal-part examples suggest linear forms that can vanish in this way. The columns of $B_\tau(t)$ encode candidate forms. Their selection is an aid to finding the certificate. Verification uses only their explicit coefficients and the conditional-square argument above. For related use of extremal constructions to select a subspace before rational verification, see Falgas-Ravry and Vaughan~\cite[Section 2.3]{FRV}.

Let $E(t)$ be the resulting host matrix. It has 456 rows, 8,033 Gram columns, 81 inequality columns and 16 equality columns. All entries are integer polynomials of degree at most 18. Call a coefficient vector \emph{strict} if each of its 20 symmetric Gram matrices is positive definite and all 81 inequality multipliers are positive. This is an open condition in $\mathbb R^{8130}$.
\begin{lemma}\label{lem:kernel}
There is an $\varepsilon>0$ such that $\ker E(t)$ contains a strict vector for every $0<t<\varepsilon$.
\end{lemma}
\begin{proof}
The following three finite computations are verified from the supplied integer data. The full checks and an example coefficient are given in Appendix~\ref{sec:program-guide}.
\begin{enumerate}
\item $\operatorname{rank}E(t)\le452$ for all sufficiently small positive $t$.
\item There is a $452\times8130$ polynomial matrix $F(t)$ whose rows belong to the row space of $E(t)$ for $t\ne0$, with a $452\times452$ minor nonzero at zero.
\item $F(0)q_0=0$ for an explicit strict rational vector $q_0$.
\end{enumerate}
Let $I$ index the columns of the minor in (2). For all small positive $t$, $F_I(t)$ is invertible. The rows of $F(t)$ are then 452 independent vectors in the row space of $E(t)$, so the two row spaces coincide by (1). Set $q(t)=q_0$ outside $I$ and set
\[
 q(t)_I=(q_0)_I-F_I(t)^{-1}F(t)q_0.
\]
Then $F(t)q(t)=0$ and hence $E(t)q(t)=0$. Since $F(0)q_0=0$, one has $q(t)\to q_0$. Openness gives strictness for every sufficiently small positive $t$.
\end{proof}

\textbf{Why a homogeneous identity proves the bound.} Suppose a minimizer of $H_{t^2}$ has $H_{t^2}<0$. Use the strict vector from Lemma~\ref{lem:kernel} in the identity $E(t)q(t)=0$ and average its 456 host identities. Each Gram contribution and each of the 81 inequality contributions is nonnegative at this minimizer. The 16 free columns have zero expectation by vertex stationarity.

The 12 four-vertex rooted flags partition all outcomes for four labelled vertices with a distinguished root. At least one has positive probability. On that flag the root expression in \eqref{eq:rootpos} equals the strictly positive number $-H_{t^2}$. Its multiplier is strictly positive as well. Its strictly positive contribution contradicts the zero sum. This proves $H_{t^2}(W)\ge0$ for every $W$ and every sufficiently small positive $t$. Equations~\eqref{eq:dilation} and~\eqref{eq:sup} now prove the power bound at every density.

\section{Why equality forces equal quasirandom parts}\label{sec:equality}
The Gram block rooted at a single arc already carries enough information to identify the equality cases. Let $s>0$ and suppose $r=\sqrt2\,s^{3/2}$. Put $p=\sqrt{8s}$. For $m$ large set $t=\sqrt{p/m}$ and $W'=W^{(m)}$. Equations~\eqref{eq:sup} and~\eqref{eq:dilation} give $H_{t^2}(W')=0$. The inequality just proved makes $W'$ a global minimizer. At this minimizer every Gram term in the homogeneous identity has expectation zero. For the edge type its Gram matrix is positive definite, so
\[
                         B_\tau(t)^{\mathsf T}v=0
\]
almost surely for the vector $v$ of four-vertex extension probabilities conditional on a sampled arc in $W'$.

On an arc $x\to y$, set $c=W'^2(y,x)$ and $\ell=W'^2(x,y)$. Here $c$ is the probability that a third point closes a triangle on the arc, while $\ell$ is the probability that it supplies a two-step path in the same direction as the arc. The quantities $8c^2-2t^2c$ and $2c^2-2c\ell$ are linear forms in $v$: for a product, use two independently sampled extension vertices. Appendix~\ref{sec:program-guide} describes the exact check that both coefficient columns lie in the column space of the $16\times8$ edge basis $B_\tau(t)$ throughout a sufficiently small positive interval. Choose $m$ so that $t$ also belongs to this interval. Both linear forms vanish. On endpoints in the same copy of $W$ the two-step paths stay in that copy. Their densities in $W$ are $m$ times their densities in $W'$. With $c,\ell$ now calculated in $W$, we obtain the two local equations
\begin{equation}\label{eq:local}
                         c(4c-p)=0,\qquad c(c-\ell)=0
\end{equation}
almost surely on a sampled arc.

\paragraph{The score orders the parts.}
Let $d_x=\int W(x,z)\,d\mu(z)$. Subtract the two path integrals and use $W(z,y)=1-W(y,z)$ to get $\ell-c=d_x-d_y$. An arc from a lower score to a higher score would have $c>\ell\ge0$, violating the second equation of~\eqref{eq:local}. Hence cross-score arcs almost surely point from higher to lower score. In particular, a directed triangle has three equal scores. Independence of the sampled vertices implies that only atoms of the score distribution contribute to $s$.

\paragraph{Internal regularity fixes a part's mass.}
Consider a score level of positive mass $w$. All its vertices have the same external degree, the mass of the lower levels. Its internal kernel $W_0$ with normalized measure therefore has constant degree, which must be $1/2$ by integration. For any tournament kernel of degree function $d$, its cyclic-triple probability is $1-3\int d^2$: a transitive triple has a unique source, and the probability that its first vertex is the source is $\int d^2$. Thus its directed triangle density is $(1-3\int d^2)/2$. In particular, $s(W_0)=1/8$.

For endpoints on this level one has $\ell=c$, so the bound $c\le p/4$ from~\eqref{eq:local} holds for almost every pair on the level, irrespective of the sampled arc's direction. An intermediate vertex on a path between these endpoints must lie in the same level. The average of $W_0^2$ is $1/4$ by internal regularity, so the global average of $c$ conditional on this level is $w/4$. Hence $w\le p$. If the positive level masses are $w_i$, then
\[
                 p^2=8s=\sum_i w_i^3\le p^2\sum_i w_i\le p^2.
\]
Equality in both inequalities forces $\sum_iw_i=1$ and $w_i=p$ for every positive level. In particular, there are $k=1/p$ levels.

\paragraph{The interiors are quasirandom.}
Each level now has $w=p$, so $c$ has average $p/4$ and is pointwise at most $p/4$. Consequently its internal two-step kernel is the constant $W_0^2=J/4$ almost everywhere. Write $W_0=(J+U_0)/2$, where $J$ is the constant-one operator. Internal regularity gives $U_0\mathbf1=0$, and $U_0^*=-U_0$, so $JU_0=U_0J=0$. It follows that $U_0^2=0$. For every $f$, $\|U_0f\|^2=-\langle f,U_0^2 f\rangle=0$, so $W_0=J/2$. This gives precisely the ordered equal quasirandom parts in Theorem~\ref{th:main}. Conversely their moments in Section~\ref{sec:constant} give equality. Finally, cycle densities are continuous on the compact space of tournament limits, so the minimum at each fixed $s$ is attained. The classification proves strictness at every nonbalanced positive density.

\clearpage
\section{Finite tournaments and the remaining extremal problem}\label{sec:finite}
For a loopless tournament $T$ on $n$ vertices write $s_T=t(C_3,T)$ and $r_T=t(C_4,T)$ with denominator $n^3$ and $n^4$, respectively. Cycles on three or four vertices cannot identify two positions in a homomorphism to $T$. To compare with the limiting theorem, replace every vertex of $T$ by a transitive interval of mass $1/n$, retaining the edges of $T$ between intervals. The resulting kernel has
\[
                       s=s_T,\qquad r=r_T+2s_T/n .
\]
Indeed a cyclic triple needs three distinct intervals. A four-cycle with a collision needs three intervals forming a cyclic triple and two consecutive positions in the repeated interval. There are four choices of that pair, and conditional on the repeated interval the internal arc points as prescribed with probability $1/2$. With two or fewer occupied intervals a cycle is impossible. Therefore
\[
                      r_T\ge\sqrt2\,s_T^{3/2}-\frac{2s_T}{n}.
\]
For any sequence with $n\to\infty$ and $s_T\to s$, its four-cycle densities have lower limit at least $\sqrt2\,s^{3/2}$. The finite correction matters already on the directed triangle, which has zero four-cycle density.

For $0<s<1/72$ between balanced points, write $f(s)$ for the true minimum. This draft gives $\sqrt2\,s^{3/2}<f(s)\le g(s)$ there. The outstanding question is whether $f(s)=g(s)$. The supporting-line reduction uses the fact that the smooth bound scales exactly when one takes equal ordered copies. An unbalanced example with one small part, when repeated $m$ times, has $m$ small parts. This explains why the same reduction alone does not give the conjectured intervening arcs.

\paragraph{An intervening density in numbers.}
At $s=1/100$, the construction has three parts of mass $a$ and a fourth of mass $b=1-3a$. The equation $3a^3+(1-3a)^3=8/100$ has a unique solution in $[1/4,1/3]$, since the left side is strictly increasing on that interval. It gives $a\approx0.297161$ and $b\approx0.108517$. Consequently the present result locates the minimum in the interval
\[
        \frac{\sqrt2}{1000}< f(1/100)
                        \ \le\ \frac{3a^4+b^4}{16}.
\]
The two ends are approximately $0.00141421$ and $0.00147074$. The upper end is attainable as a four-cycle density. It is equality at that end which the full conjecture predicts for the minimum.

\clearpage
\appendix
\section{A reader's guide to the exact certificate}
\label{sec:program-guide}

The certificate is a list of proposed identities and witnesses. A reader can
check it by running one command in the directory containing the verifier:
\begin{verbatim}
python verify_all.py
\end{verbatim}
Use Python with assertions enabled, NumPy, SymPy and a C++17 compiler named
\texttt{c++}. The reference environment uses Python 3.12, NumPy 2.3.5, SymPy
1.14 and GCC 14.2 on a little-endian machine. Allow about a gigabyte of RAM.
The driver compiles three enumerators in a temporary directory, rebuilds the
polynomial matrix $E(t)$ and performs the checks below. The supplied
certificates suffice without an optimization package. All file indices start
at zero.

\subsection{From a tournament to one row}

The common header \texttt{tournaments.hpp} encodes a labelled tournament by
one integer. For $i<j$ the bit in position $j(j-1)/2+i$ records $i\to j$.
The program \texttt{enumerate.cpp} takes the least mask in each
vertex-permutation orbit, giving the 456 hosts on seven vertices. For each
host it runs through the $5{,}040$ orders of its vertices. For a Gram block it
first reads the labelled roots, then the first extension, then the second.
Only the free vertices within an extension may be permuted when identifying
its flag. Any unused seventh vertex completes the ordering. The resulting
integer table $M$ is symmetric because the two extensions may be interchanged.

If $B(t)=\sum_i B_i t^i$ is the basis recorded for this block, the coefficient
of $t^d$ in the transformed table is
$\sum_{i+j=d}B_i^{\mathsf T} M B_j$.
The program \texttt{system.py} stores the upper triangle in row order and
doubles each off-diagonal entry. Indeed a symmetric variable $Q_{ij}$,
$i<j$, occurs twice in the matrix inner product. The 20 upper triangles
supply 8,033 columns. The two scalar enumerators
\texttt{edge\_vertex.cpp} and \texttt{vertex\_clone.cpp} supply another 97.
A positive power factor $t^e$ prescribed for a scalar column preserves the
sign of its expectation for every $t>0$.

\paragraph{One coefficient by hand.}
In the rooted four-vertex family choose the transitive flag $G$ with its source
as the root $x$. For an order of a seven-vertex host, read $G$ on its first
four vertices. Write $u,v,w$ for the remaining three, $I_G$ for the flag
indicator and $[a b c]$, $[a b c d]$ for the indicators of directed cycles in
the displayed order. The contribution before the prescribed power shift is
\[
 I_G\bigl(-32[xuvw]+18t^2[xuv]+6t^2[uvw]-t^6\bigr).
\]
Here the last constant is counted once whenever $G$ occurs. Summing the
expression over all orders, dividing by $7!$ and averaging over hosts gives
the rooted inequality multiplied by 32 and weighted by $I_G$. In particular,
stationarity makes this expectation $-32H_{t^2}\Pr(G)$. An individual host
can give a negative entry. For the transitive seven-vertex host every cycle
indicator vanishes and the root is the source of the first four vertices in
exactly $7!/4=1{,}260$ orders. The stored shift for $G$ is $e=4$, so the
entry of $E(t)$ in row 0, column 8,101 is $-1{,}260t^{10}$. This little
calculation checks the orientation convention, the sign of the constant,
the normalization and the treatment of unused vertices in the shorter terms.

\subsection{Reading the four certificate files}

All four files under \texttt{data/} are gzip-compressed JSON. The table gives
their logical content. An independent implementation can reconstruct $E(t)$
from the first file and the enumeration rules above.
\begin{center}
\small
\begin{tabular}{@{}p{.20\linewidth}p{.74\linewidth}@{}}
\hline
File & Fields used by the verifier\\
\hline
\texttt{system.json.gz} &
\texttt{bases} gives each $B_i$ in ascending powers of $t$, with original
flags as rows and reduced basis vectors as columns.
\texttt{scalar\_shifts} gives the 97 exponents in column order.\\[2pt]
\texttt{rank.json.gz} &
\texttt{L} projects the host rows. \texttt{rows} and \texttt{columns}
identify a pivot submatrix of $LE(t)$, with columns numbered as in $E$.
\texttt{nodes} lists the interpolation arguments.\\[2pt]
\texttt{jet.json.gz} &
Each entry in \texttt{rounds} contains retained row indices and sparse
\texttt{annihilator} rows, stored as index--coefficient pairs.
\texttt{final\_rows}, \texttt{pivot\_columns} and \texttt{modulus}
identify the final minor and the prime used to check it.\\[2pt]
\texttt{tail.json.gz} &
\texttt{base}, \texttt{dc}, \texttt{cols} and \texttt{delta} encode the
integer numerator of a null vector.
\texttt{den} sets its normalization. \texttt{P} contains one square
congruence matrix for each Gram block.\\
\hline
\end{tabular}
\end{center}

\paragraph{Why the upper-rank check covers real parameters.}
In \texttt{rank\_upper.py} the $18\times456$ integer matrix $L$ has full
row rank, witnessed by $\det(LL^{\mathsf T})\ne0$. In $A(t)=LE(t)$ only
1,416 columns survive. For chosen sets $R,I$ of 14 rows and 14 columns,
write $D(t)=\det A_{R,I}(t)$. At each integer $t=1,\ldots,109$ the
program checks $D(t)\ne0$ and the exact row identity
\[
 D(t)A_{j,*}(t)
   = A_{j,I}(t)\operatorname{adj}(A_{R,I}(t))A_{R,*}(t)
     \qquad(j\notin R).
\]
Each difference in this equation is a bordered minor up to sign. Its degree
is at most the sum of the 14 pivot-column degrees plus the maximum degree
of one extra column, which gives 108. A polynomial of degree at most 108
with 109 distinct roots vanishes identically. Wherever $D(t)\ne0$ the
projected matrix therefore has rank 14. At most $456-18=438$ dimensions
were lost in projecting, so $E(t)$ has rank at most 452. The finitely many
roots of $D$ leave an interval immediately to the right of zero on which
this conclusion holds.

\paragraph{Recovering equations at zero.}
Some independent rows coalesce as $t\to0$. For example,
$(1,0)$ and $(1,t)$ coincide at zero, although their difference divided by
$t$ is the independent row $(0,1)$. In each of its six rounds,
\texttt{jet\_check.py} keeps the rows specified by a selector $S$ and
forms the other rows using a sparse matrix $C$. It checks that $C$ pairs each
omitted row with a nonzero coefficient and uses only retained rows in its
remaining terms. The constant row change is then invertible. If the current
polynomial matrix is $M(t)=\sum M_i t^i$, the verifier also checks $CM_0=0$.
Stacking $SM_i$ above $CM_{i+1}$ gives the new coefficient of $t^i$, since
the lower rows have been divided exactly by $t$. Six rounds require only the
first seven coefficient matrices of $E$. The retained counts are
$428,428,449,449,450,450$. Selecting the final 452 rows gives $F(0)$.
Elimination modulo the checked prime $1{,}000{,}003$ proves that its selected
square minor has nonzero determinant over the integers.

\paragraph{Checking a strict solution.}
Multiply \texttt{base} by \texttt{dc} and add each entry of
\texttt{delta} at the coordinate specified by \texttt{cols}, obtaining an
integer vector $z$. The two positive factors \texttt{dc} and \texttt{den}
give the common denominator of the recorded rational solution. Homogeneity
makes it sufficient to check $F(0)z=0$. The program next unpacks $z$ into
symmetric matrices and scalar multipliers. For each matrix $Q$ it forms
$D=PQP^{\mathsf T}$ and checks
\[
             D_{ii}>\sum_{j\ne i}|D_{ij}|\quad\text{for every }i.
\]
These inequalities imply $D$ is positive definite by
$2|v_iv_j|\le v_i^2+v_j^2$. They also imply the square matrix $P$ has
full rank, so $Q$ is positive definite. The program checks the next 81
coordinates are positive. The final 16 multiply stationarity identities and
may have either sign.

\paragraph{Equality and arithmetic.}
The last stage, \texttt{verify\_rigidity.py}, independently enumerates the
16 four-vertex flags of the ordered edge type and builds the two columns for
$8c^2-2t^2c$ and $2c^2-2c\ell$. It finds an eight-row nonsingular minor of
the edge basis at $t=1$. After adjoining the columns it checks the rank by
rational elimination at enough integer arguments to force each
single-column bordered minor to vanish. This proves membership in the
eight-dimensional basis for all sufficiently small positive $t$.

The host counts are bounded by $7!$ per block. If a basis has $b$ coefficient
matrices and largest absolute entry $K$, each transformed coefficient is at
most $2\cdot7!\,bK^2$ in absolute value, including the off-diagonal factor.
The verifier checks this fits in signed 64-bit arithmetic, and checks
corresponding absolute bounds before the projection and sparse row
combinations. Modular elimination reduces residues after each pivot. The
determinants, null-vector products and positivity checks use arbitrary-size
integers or exact fractions. A successful run reports the upper rank
calculation, the nonzero minor, the homogeneous identity, 20 positive
definite matrices, 81 positive multipliers and the two equality columns.

\section*{Provenance and review}
This draft, the certificate and the verification programs were prepared with OpenAI Codex in response to a research question about the Linial--Morgenstern problem. The integer verifier was run from the accompanying source. The proposed proof is offered for independent human review, in particular of the translation from local variations into host columns and the passage from exact finite calculations to the all-density conclusion.


\begin{thebibliography}{9}\small
\bibitem{LM}
N.~Linial and A.~Morgenstern,
On the number of 4-cycles in a tournament,
\emph{J. Graph Theory} \textbf{83} (2016), 266--276.
\href{https://arxiv.org/abs/1405.1576}{arXiv:1405.1576}.
\href{https://doi.org/10.1002/jgt.21996}{Published version}.

\bibitem{CGKN}
T.~F.~N. Chan, A.~Grzesik, D.~Kr\'al' and J.~A. Noel,
Cycles of length three and four in tournaments,
\emph{J. Combin. Theory Ser.~A} \textbf{175} (2020), article 105276.
\href{https://arxiv.org/abs/1902.00572}{arXiv:1902.00572}.
\href{https://doi.org/10.1016/j.jcta.2020.105276}{Published version}.

\bibitem{MT}
J.~Ma and T.~Tang,
Minimizing cycles in tournaments and normalized $q$-norms,
\emph{Combinatorial Theory} \textbf{2} (2022), no.~3, article~6.
\href{https://arxiv.org/abs/2011.14142}{arXiv:2011.14142}.
\href{https://doi.org/10.5070/C62359154}{Published version}.

\bibitem{ChG}
F.~R.~K. Chung and R.~L. Graham,
Quasi-random tournaments,
\emph{J. Graph Theory} \textbf{15} (1991), 173--198.
\href{https://doi.org/10.1002/jgt.3190150206}{Published version}.

\bibitem{Thorn}
E.~Th\"ornblad, Decomposition of tournament limits,
\emph{European J. Combin.} \textbf{67} (2018), 96--125.
\href{https://arxiv.org/abs/1604.04271}{arXiv:1604.04271}.
\href{https://doi.org/10.1016/j.ejc.2017.07.023}{Published version}.

\bibitem{Raz}
A.~A. Razborov, Flag algebras,
\emph{J. Symbolic Logic} \textbf{72} (2007), 1239--1282.
\href{https://doi.org/10.2178/jsl/1203350785}{Published version}.

\bibitem{FRV}
V.~Falgas-Ravry and E.~R. Vaughan,
Applications of the semi-definite method to the Tur\'an density problem for
3-graphs, \emph{Combin. Probab. Comput.} \textbf{22} (2013), 21--54.
\href{https://arxiv.org/abs/1110.1623}{arXiv:1110.1623}.
\href{https://doi.org/10.1017/S0963548312000508}{Published version}.

\end{thebibliography}
\end{document}